\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,tikz}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}
\usepackage{tikz-cd}
\definecolor{vegasgold}{rgb}{0.77, 0.7, 0.35}
\definecolor{darkgoldenrod}{rgb}{0.72, 0.53, 0.04}
\definecolor{gold(metallic)}{rgb}{0.83, 0.69, 0.22}

\hypersetup{
 colorlinks=true,
 linkcolor=darkgoldenrod,
 filecolor=brown,
 urlcolor=gold(metallic),
 citecolor=darkgoldenrod,
}

\usepackage{enumitem}
\usepackage[nameinlink,capitalize]{cleveref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\F}{\mathbb F}

\newcommand{\A}{\mathcal A}
\newcommand{\Mg}{\mathcal M}
\newcommand{\Sg}{\mathcal S}
\newcommand{\Tg}{\mathcal T}
\newcommand{\calP}{\mathcal P}
\newcommand{\ssg}{\mathrm{ss}}
\DeclareMathOperator{\Jac}{Jac}

\DeclareMathOperator{\NP}{NP}

\author[A.~Ray]{Anwesh Ray}
\address{Chennai Mathematical Institute, H1, SIPCOT IT Park, Siruseri, Kelambakkam 603103, Tamil Nadu, India.}
\email{anwesh@cmi.ac.in}

\begin{document}
\raggedbottom

\title[Supersingular curves and Newton polygons]{Supersingular curves and Oort's conjecture on Newton polygons}
\date{27 Nov, 2026}
\begin{abstract}
Let $k$ be an algebraically closed field of characteristic $p>0$.
Van der Geer asked which genera occur for smooth supersingular curves
in a fixed prime characteristic. We show that genera five and six
occur for every prime $p$. More precisely, in each of these two
genera the locus of smooth supersingular curves over $k$ has an
irreducible component of dimension at least three. We also prove
that if $C_1$ and $C_2$ are smooth curves over $k$ of positive
genera $g_1$ and $g_2$ with $g_1+g_2\leq 5$, then there is a
smooth curve over $k$ of genus $g_1+g_2$ whose Jacobian has the
same Newton polygon as $\Jac(C_1)\times\Jac(C_2)$. This verifies
Oort's amalgamation conjecture in total genus at most five.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $k$ be an algebraically closed field of characteristic $p>0$.
Throughout, a smooth curve over $k$ is understood to be projective
and connected. To each such curve $C$ of genus $g$ one associates a
Newton polygon $\NP(C)$. Its $2g$ slopes describe the action of
Frobenius on the $p$-divisible group of the Jacobian $\Jac(C)$. A
curve is called \emph{supersingular} when all these slopes are
$1/2$. In genus one, this condition is equivalent to the elliptic
curve having no nonzero point of order $p$ over $k$. In higher genus,
Jacobians with no nonzero point of order $p$ can have different
Newton polygons.

Fix a prime $p$. Van der Geer asked which genera occur for smooth
supersingular curves in characteristic $p$ \cite[Question~11.1]{VdG2001}.
Does every integer $g\geq 1$ occur as the genus of a smooth projective
connected curve over $\overline{\mathbb{F}}_p$ whose Jacobian is
supersingular? Oort observed that an affirmative answer would follow from his
conjecture on the amalgamation of Newton polygons
\cite[Conjecture~8.5.7 and the discussion in~8.5.8]{Oort2005}.

\par In characteristic $2$, van der Geer and van der Vlugt constructed,
for every $g\geq 1$, a smooth supersingular curve of genus $g$
defined over the prime field $\mathbb{F}_2$
\cite[Theorem~3.5]{vdGvdV}. Oort proved that for every prime $p$ there exists a smooth
supersingular curve of genus three over $\overline{\mathbb{F}}_p$
\cite{Oort1991}. Kudo, Harashita and Senda proved the corresponding
result in genus four \cite{KHS}. Pries subsequently gave a proof using the
dimensions of Newton strata \cite[Theorem~1.1]{Pries}. In genus
five, Booher and Pries constructed a smooth supersingular curve
for every prime $p\equiv3\pmod4$ as an unramified double cover of a
genus-three curve \cite[Theorem~1.2]{BP}. Their work on abelian
covers of the projective line gives further sets of primes in genera
five and six \cite[Theorem~6.1]{BPcm}. Our first result treats the
two genera in every characteristic.

\begin{theorem}\label{thm:sup}
For every prime $p$ and each $g\in\{5,6\}$, there is a smooth
supersingular curve of genus $g$ over $k$. The locus of such curves
in the moduli space of smooth genus-$g$ curves has an irreducible
component of dimension at least three.
\end{theorem}

The second result concerns a conjecture of Oort. Given two Newton
polygons $\xi_1$ and $\xi_2$, write $\xi_1\oplus\xi_2$ for the
polygon obtained by combining the two lists of slopes, with their
multiplicities, and arranging them in increasing order. This is the
operation on Newton polygons induced by the product of abelian
varieties. Oort conjectured that if each $\xi_i$ occurs on the
Jacobian of a smooth curve over $k$, then $\xi_1\oplus\xi_2$ also
occurs on the Jacobian of a smooth curve over $k$
\cite[Conjecture~8.5.7]{Oort}. Applying the conjecture repeatedly to
a supersingular elliptic curve would give a smooth supersingular
curve of every genus.

\begin{theorem}\label{thm:five}
Let $C_1,C_2$ be smooth curves over $k$ of positive genera $g_1,g_2$
with $g_1+g_2\le5$. There is a smooth curve $C$ over $k$ of genus
$g_1+g_2$ such that $\NP(C)=\NP(C_1)\oplus\NP(C_2)$.
\end{theorem}

To see the difficulty in genus five, recall that the closed Torelli
locus also contains Jacobians of reducible curves. For example, take
smooth supersingular curves $C_2$ and $C_3$ of genera two and three
and identify a point of $C_2$ with a point of $C_3$. The resulting
curve has genus five, and its Jacobian is the product
$\operatorname{Jac}(C_2)\times\operatorname{Jac}(C_3)$ with the
product polarization. This product is supersingular and lies on the
boundary of the Torelli locus. The closed Torelli locus and the supersingular locus have
dimensions $12$ and $6$, respectively, in the $15$-dimensional
moduli space of principally polarized abelian fivefolds. Thus every
irreducible component of their intersection has dimension at least
$12+6-15=3$. The products just described already form a family of
dimension three. The dimension bound alone therefore gives no reason for the
intersection to contain the Jacobian of a smooth curve of genus five. In genus six the same count gives a lower bound of $15+9-21=3$.
Here one can glue two smooth supersingular curves of genus three.
Each Jacobian varies in two parameters, so their products form a
four-dimensional family in the boundary. This family alone already
exceeds the lower bound for the intersection.

We begin with two smooth curves whose Jacobians are superspecial. In
genus five we take curves of genera two and three, and in genus six
we take two curves of genus three. Gluing the curves at a point gives
a reducible curve whose Jacobian is the product of the two Jacobians.
Write $X$ for this product, equipped with its product polarization.
We would like to vary $X$ in a family of supersingular abelian
varieties and show that some member of the family is the Jacobian of
a smooth curve. To find such a family, we keep track of how we arrive at $X$. We
choose a chain of isogenies from a superspecial abelian variety $Y$
to $X$. Each step in the chain is a quotient by a finite subgroup
scheme, and the polarizations at successive steps are compatible.
The chain is called a rigid polarized flag because the composite map
from $Y$ to $X$ determines all the intermediate steps. There can,
however, be several such maps ending at the same $X$. This gives us
a choice. Once we have chosen the flag, we keep its polarized source
$Y$ fixed and allow the successive quotients, and hence the endpoint,
to vary. Every endpoint remains supersingular because it is isogenous
to $Y$.

We first explain the role of the flag in the proof of
Theorem~\ref{thm:sup}. Suppose that $p$ is odd and that $C_1$ and
$C_2$ are smooth superspecial curves of genera $s$ and $t$,
respectively. We take $(s,t)=(2,3)$ in genus five and $(s,t)=(3,3)$
in genus six. Set $X_i=\Jac(C_i)$ and give $X=X_1\times X_2$ the
product polarization. Gluing $C_1$ and $C_2$ at a point gives a
curve with Jacobian $X$. Thus $X$ belongs to the closed Torelli
locus $\Tg_g$, where $g=s+t$. We seek a family of supersingular
Jacobians through $X$ whose general member is the Jacobian of a
smooth curve.

Consider first the case of genus five. We start with two smooth
curves, one of genus two and one of genus three, whose Jacobians
$X_1$ and $X_2$ are superspecial. Gluing the curves at a point gives
a reducible curve of genus five with Jacobian $X_1\times X_2$. We
want to find a smooth curve of genus five whose Jacobian is still
supersingular. The difficulty is that we can already obtain a
three-dimensional family of supersingular Jacobians simply by
varying the two factors of the product. Every curve obtained by
this construction is still reducible.

We therefore keep track of one additional piece of information at
$X_1\times X_2$. We choose a chain of polarized isogenies ending at
this product, as in Lemma~\ref{l:flag}. We then hold the source of
the chain fixed and allow the isogenies and their endpoint to vary.
The reason for choosing a particular chain is the following
consequence of Proposition~\ref{p:exclude}. If the general endpoint
of such a family is a product, its factors must again have
dimensions two and three, and \emph{both} must have $a$-number at
least two. This last assertion is the purpose of the Hermitian
construction in Section~\ref{sec:lattices}. The chosen chain gives
a vector of nonzero norm in the Hermitian space of each factor.
Proposition~\ref{p:exclude} shows that if a general factor had
$a$-number one, the corresponding vector would have norm zero.

We can now count the products that remain possible. Supersingular
abelian surfaces form a one-dimensional locus, and only finitely
many of them have $a$-number at least two. Supersingular abelian
threefolds form a two-dimensional locus, and those with $a$-number
at least two form a locus of dimension at most one. Both bounds
follow from Proposition~\ref{p:LO}, since the general point of
each component has $a$-number one. Thus, if the general endpoint
were a product, its surface factor could take only finitely many
values and its threefold factor could vary in at most one parameter.
The family of endpoints would have dimension at most one.

On the other hand, Section~\ref{sec:sup} shows that every component
of the space of flags through our chosen flag, with endpoint in
the closed Torelli locus, has dimension at least three. Only
finitely many flags with the fixed polarized source can have the
same endpoint, so the family of endpoints also has dimension at
least three. This contradicts the upper bound of one for a family
whose general endpoint is a product. The general endpoint is
therefore indecomposable. It is supersingular because it is
isogenous to the fixed source, and it is the Jacobian of a smooth
curve because it is an indecomposable point of the closed Torelli
locus.

In genus six we start with two superspecial Jacobians of dimension
three. The lower bound is again three. If the general endpoint were
a product, each of its two threefold factors would have $a$-number
at least two. Each could vary in at most one parameter, giving an
upper bound of two for the family of products. This proves the same
conclusion in genus six. As explained in Section~\ref{sec:sup},
the required starting curves exist for $p\geq5$ in genus five and
for odd $p$ in genus six. For $p=2$ we use the smooth curves of
van der Geer and van der Vlugt \cite{vdGvdV}, and for $g=5$ and
$p=3$ we use those of Booher and Pries \cite[Theorem~1.2]{BP}.
At any of these smooth Jacobians the intersection dimension bound
again gives a family of dimension at least three. This completes
the proof of Theorem~\ref{thm:sup}.

For the remaining genus-five case in Theorem~\ref{thm:five} admits a
shorter argument, we seek a smooth curve whose Jacobian has three
slopes $1/3$, four slopes $1/2$, and three slopes $2/3$. To obtain
a starting point with exactly these slopes, we take a genus-two
Jacobian with all four slopes equal to $1/2$ and a genus-three
Jacobian with slopes $1/3$ and $2/3$, each occurring three times.
The slopes of their product are the combined slopes of the two
factors.

Here we can work directly in the closed Torelli locus. By
Lemma~\ref{l:mixed}, the locus with exactly the prescribed polygon
has codimension seven in $\A_5$. The closed Torelli locus has
dimension twelve, so every component of the intersection through
our product has dimension at least $12-7=5$. Suppose that the
general member of one such component were a product.
Lemma~\ref{l:product-specialization} forces it to split into a
genus-two Jacobian and a genus-three Jacobian: these are the
dimensions of the two indecomposable factors at our chosen point.
Both factors have $p$-rank zero, since the product has no slope
zero. The spaces of smooth curves of $p$-rank zero in genera two
and three have dimensions one and three, respectively
\cite[Theorem~4.1]{AP}. Their products can therefore form a family
of dimension at most four. This contradicts the lower bound of
five. Hence the general member is the Jacobian of a smooth curve
with the prescribed slopes. Section~\ref{sec:mixed} combines this
case with Theorem~\ref{thm:sup} and the results of Pries
\cite{Pries} to prove Theorem~\ref{thm:five}.

\subsection*{Declarations}
\begin{description}
     \item[Conflict of interest] There is no conflict of interest to report.
    \item[Availability of data and materials] No data was generated or analyzed in obtaining the results in this article.
    \item[Funding] No funding was received during the preparation of this article.
    \item[Use of artificial intelligence]
The author used ChatGPT 6.1 Sol as an exploratory tool to study related papers and to assist in correcting mistakes in the article. It was not used to assist in writing the paper or in proving the results.
\end{description}

\section{Preliminaries}\label{sec:flags}

In this section, we discuss preliminary notions and set up notation. Recall that $k$ is an algebraically closed field of characteristic $p>0$. Given an abelian variety $A$, a principal
polarization is an isomorphism $A\to A^\vee$ to the dual abelian
variety induced by an ample line bundle. The Jacobian of a smooth
curve carries a canonical principal polarization. Denote by $\Mg_g$ the moduli stack of smooth
curves of genus $g\ge2$ over $k$, and by $\A_g$ the moduli stack of
principally polarized abelian varieties of dimension $g$. The Torelli morphism takes a curve to its polarized Jacobian.
Denote by $\Tg_g$ the closure of its image in $\A_g$. For $g\geq 2$, the moduli stack $\Mg_g$ has dimension $3g-3$, and
$\A_g$ is smooth over $k$ of dimension $g(g+1)/2$
\cite[Section~2.3]{Pries}. By Torelli's theorem, the morphism
$\Mg_g\to\A_g$ has finite geometric fibres. Since $\Tg_g$ is the
closure of its image, it follows that $\dim\Tg_g=\dim\Mg_g=3g-3$.

The points of $\Tg_g$ are the Jacobians of stable curves of
\emph{compact type} \cite[Section~2.2]{Pries}. A nodal curve is of
compact type if its dual graph, with a vertex for each irreducible
component and an edge for each node, is a tree. Let $A/k$ be an abelian variety of dimension $g$. Its $p$-divisible
group $A[p^\infty]$ is union $\bigcup_n A[p^n]$. The kernel $\alpha_p$ of
Frobenius on the additive group has coordinate ring $k[t]/(t^p)$. The \emph{$p$-rank}
$f(A)$ is defined by $\#A[p](k)=p^{f(A)}$, and the \emph{$a$-number}
is $a(A)=\dim_k\operatorname{Hom}(\alpha_p,A)$.

Write $W=W(k)$ for the Witt ring of $k$, $K_0=W[1/p]$ for its
fraction field and $\sigma$ for its Frobenius automorphism.
The ring $W$ is a discrete valuation ring with uniformizer $p$ and
residue field $k$, and $\sigma$ induces $x\mapsto x^p$ on $k$.
Dieudonn\'e theory gives a linear description of the $p$-power
torsion of $A$. It associates to $A[p^\infty]$ a free $W(k)$-module
of rank $2g$, which we denote by $D(A)$, together with two operators,
the Frobenius $F$ and the Verschiebung $V$. For each $n\geq 1$, the
quotient $D(A)/p^nD(A)$, with its induced operators, determines the
finite group scheme $A[p^n]$ up to isomorphism.

The Newton slopes are those of $F$ on $D[1/p]$, and the multiplicity of $a/b$ is divisible by $b$.
List the $2g$ slopes in nondecreasing order as
$\lambda_1,\ldots,\lambda_{2g}$, counting each with its multiplicity.
The Newton polygon starts at $(0,0)$. At the $i$-th step, draw a line
segment one unit to the right and $\lambda_i$ units up. The
slopes sum to $g$ and polygon ends at $(2g,g)$. It follows from duality that the multiplicity of a slope $\lambda$ equals that of
$1-\lambda$, and the multiplicity of slope zero equals $f(A)$.
We write $\ssg$ for the supersingular elliptic polygon with slopes
$1/2,1/2$ and $\ssg^j$ for the sum of $j$ copies. 
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.77cm,y=.77cm,
    axis/.style={->,thin,black!65},
    guide/.style={densely dotted,thin,black!20},
    polygon/.style={draw=blue!45!black,line width=1.1pt},
    ticklabel/.style={font=\footnotesize,inner sep=2pt}]

  \foreach \copies/\offset in {1/0,2/4.1,3/10.2} {
    \begin{scope}[shift={(\offset,0)}]
      \pgfmathtruncatemacro{\endpoint}{2*\copies}

      \foreach \x in {1,...,\endpoint}
        \draw[guide] (\x,0) -- (\x,\copies);
      \foreach \y in {1,...,\copies}
        \draw[guide] (0,\y) -- (\endpoint,\y);
      \draw[axis] (0,0) -- ({\endpoint+.38},0);
      \draw[axis] (0,0) -- (0,{\copies+.38});

      \node[ticklabel,below left] at (0,0) {$0$};
      \foreach \x in {1,...,\endpoint}
        \draw[black!65] (\x,0) -- ++(0,-.07)
          node[ticklabel,below] {$\x$};
      \foreach \y in {1,...,\copies}
        \draw[black!65] (0,\y) -- ++(-.07,0)
          node[ticklabel,left] {$\y$};

      \draw[polygon] (0,0) -- (\endpoint,\copies);
      \foreach \i in {0,...,\copies}
        \fill[blue!45!black] ({2*\i},\i) circle[radius=2pt];
      \foreach \i in {1,...,\copies}
        \draw[polygon,fill=white]
          ({2*\i-1},{\i-.5}) circle[radius=1.8pt];

      \node at (\copies,-.88)
        {\ifnum\copies=1 $\ssg$\else $\ssg^{\copies}$\fi};
    \end{scope}
  }
\end{tikzpicture}
\caption{The supersingular Newton polygons $\ssg$, $\ssg^2$ and
$\ssg^3$. Each segment between consecutive filled dots is one copy
of $\ssg$.}
\label{fig:supersingular-powers}
\end{figure}

The
Newton stratum $\A_g[\xi]$ consists of the abelian varieties with
polygon $\xi$. In particular $\Sg_g=\A_g[\ssg^g]$ is the
supersingular locus. Over $k$, a supersingular abelian variety is isogenous to a product
of supersingular elliptic curves. It is called \emph{superspecial}
if it is isomorphic to such a product as an abelian variety.
Equivalently $a(A)=g$, or $FD=VD$
\cite[Sections~4--5]{GH}. In this case $F^2D=pD$ as lattices.

An isogeny $b:B\to A$ induces an inclusion $b^*:D(A)\to D(B)$
which becomes an isomorphism over $K_0$. We use this map to view the
two modules as lattices in the same vector space. The source $B$
then corresponds to the larger lattice. A principal polarization on
$A$ gives $D(A)$ a perfect alternating pairing with
$\langle Fx,Fy\rangle=p\,\sigma(\langle x,y\rangle)$. For a
lattice $L$ in $D(A)[1/p]$, set
$L^t=\{x:\langle x,L\rangle\subset W\}$. Thus $D(A)^t=D(A)$.
Let $b:B\to A$ be an isogeny and let $\lambda:A\to A^\vee$ be
the given principal polarization. Its pullback to $B$ is the
polarization $\lambda_B=b^\vee\circ\lambda\circ b:B\to B^\vee$.
Set $L=D(B)$. By contravariance, $\lambda_B$ induces an injection
$D(\lambda_B):D(B^\vee)\hookrightarrow L$. Under the rational
pairing induced by $\lambda$, the image of this map consists of
the vectors that pair integrally with every element of $L$. Thus
its image is precisely the dual lattice $L^t$.

Let $K_p$ denote the $p$-primary part of $\ker(\lambda_B)$.
Exactness of contravariant Dieudonn\'e theory gives
\[
  0 \longrightarrow D(B^\vee)
    \xrightarrow{D(\lambda_B)} L
    \longrightarrow D(K_p) \longrightarrow 0.
\]
Consequently $D(K_p)\simeq L/L^t$. In particular, when $b$ has
$p$-power degree, this quotient describes the entire kernel of
the pullback polarization.

We now describe the flags used in Theorem~\ref{thm:sup}. A
polarized flag of Li--Oort type is a chain of isogenies
\[
  Y_{g-1}\longrightarrow Y_{g-2}\longrightarrow\cdots
            \longrightarrow Y_1\longrightarrow Y_0 .
\]
Every $Y_i$ has dimension $g$. The source $Y_{g-1}$ is superspecial,
the endpoint $Y_0$ has a principal polarization, and each $Y_i$
carries its pullback. At the $i$-th arrow the kernel is isomorphic
over $k$ to $\alpha_p^i$. There are also compatibility conditions on
the polarizations, see \cite[Definition~4.1 and Section~5]{GH} for further details.

Write $\rho_i:Y_i\to Y_{i-1}$ for the $i$-th isogeny, and set
$M_i=D(Y_i)$, $D=M_0$ and $H=M_{g-1}$. Pullback by $\rho_i$
identifies $M_{i-1}$ with a sublattice of $M_i$. Thus the chain of
isogenies gives a chain of lattices
\[
  D=M_0\subset M_1\subset\cdots\subset M_{g-1}=H
\]
in the common rational Dieudonn\'e module $D[1/p]$. The quotient
$M_i/M_{i-1}$ is the Dieudonn\'e module of $\ker(\rho_i)$. Since
$\ker(\rho_i)\simeq\alpha_p^i$ and the module of $\alpha_p$ is a
one-dimensional $k$-vector space on which $F$ and $V$ are zero,
this quotient has dimension $i$ over $k$. In particular, both
$FM_i$ and $VM_i$ are contained in $M_{i-1}$.

We take dual lattices with respect to the pairing induced by the
principal polarization on $Y_0$, so $D^t=D$. For an abelian variety
$Y$, write $Y[F^r]$ for the kernel of the $r$-fold relative
Frobenius $Y\to Y^{(p^r)}$. The polarization on the source
$Y_{g-1}$ has kernel $Y_{g-1}[F^{g-1}]$, which gives
$H^t=F^{g-1}H$. At each stage $i$, the quotient $M_i/M_i^t$
describes the kernel of the pullback polarization on $Y_i$. The
polarization condition requires that every composition of $i$
operators chosen from $F$ and $V$ act as zero on this quotient.
Equivalently, $(F,V)^iM_i\subseteq M_i^t$. For example, when
$i=2$ this reads $F^2M_2+pM_2+V^2M_2\subseteq M_2^t$, since
$FV=VF=p$ \cite[Definition~4.1 and Section~5]{GH}. Recall that $FM_j\subseteq M_{j-1}$
at each step of the flag. Starting at $H=M_{g-1}$ and applying this
inclusion $g-1-i$ times gives $F^{g-1-i}H\subseteq M_i$. We also
have $D\subseteq M_i$, since $D=M_0$ is the first lattice in the
chain. Thus every flag satisfies $D+F^{g-1-i}H\subseteq M_i$.
The flag is called \emph{rigid} if equality holds for every $i$
\cite[Section~5]{GH}.

This condition also has a description in terms of the isogenies
themselves. Let $\rho:Y_{g-1}\to Y_0$ be their composite and set
$K=\ker(\rho)$. In a rigid flag, the kernel of the intermediate map
$Y_{g-1}\to Y_i$ is precisely $K\cap Y_{g-1}[F^{g-1-i}]$
\cite[Definition~3.1]{KYY}. For instance, when $g=3$ the flag is
$Y_2\to Y_1\to Y_0$. Its only intermediate variety is
$Y_1=Y_2/(K\cap Y_2[F])$, and its lattice is $M_1=D+FH$.

It follows that fixing the composite isogeny $\rho$ determines a
rigid flag up to isomorphism. On fixing the endpoint $Y_0$, we note that several rigid flags may end at the same
$Y_0$. For a fixed superspecial abelian variety $Y$ with polarization
$\eta$ satisfying $\ker(\eta)=Y[F^{g-1}]$, we write $\calP'_\eta$
for the moduli space of rigid flags starting at $(Y,\eta)$. Its
endpoint map sends each flag to $Y_0$ with its principal polarization.
\begin{proposition}[Li--Oort, Oda--Oort]\label{p:LO}
The following assertions hold.
\begin{enumerate}
\item Let $(A,\lambda)$ be a principally polarized supersingular
abelian variety of dimension $g\ge2$. There is a rigid flag
\[
  Y_{g-1}\longrightarrow Y_{g-2}\longrightarrow\cdots
  \longrightarrow Y_0=A
\]
whose source $Y_{g-1}$ is superspecial and whose endpoint carries
the given polarization $\lambda$.

Now fix a polarized source $(Y,\eta)$ as above. The space
$\calP'_\eta$ of rigid flags starting at $(Y,\eta)$ is smooth and
irreducible of dimension $\lfloor g^2/4\rfloor$. Its endpoint map
$e_\eta:\calP'_\eta\to\Sg_g$ sends a flag to its principally
polarized endpoint. This map is quasi-finite. Every irreducible component of $\Sg_g$ has dimension
$\lfloor g^2/4\rfloor$ and contains a dense open subset on which
$a(A)=1$.

\item Let $(A,\lambda)$ be a principally polarized supersingular
abelian variety of dimension $s\ge2$, and suppose that $a(A)=1$.
There is a superspecial abelian variety $B$ and an isogeny
$b:B\to A$ with the following property. Given a superspecial
abelian variety $C$ and a homomorphism $u:C\to A$, there is a
unique homomorphism $v:C\to B$ such that $u=b\circ v$. This
property determines $b:B\to A$ up to unique isomorphism over $A$.
It is called the \emph{minimal superspecial isogeny} to $A$.

The kernel of the pullback polarization $b^*\lambda$ on $B$ is
exactly $B[F^{s-1}]$, the subgroup scheme killed by the
$(s-1)$-fold relative Frobenius of $B$. To express this in terms
of lattices, use $b^*:D(A)[1/p]\to D(B)[1/p]$ to identify the two
rational Dieudonn\'e modules, and set $L=D(B)$. With respect to
the pairing induced by $\lambda$, the dual lattice of $L$ is
$L^t=F^{s-1}L$.
\end{enumerate}
\end{proposition}

\begin{proof}
For part~(1), Li and Oort show that every principally polarized
supersingular abelian variety occurs as the endpoint of a rigid
flag \cite[Propositions~4.1 and~4.3]{LO}. The assertions about the
flag spaces and their endpoint maps are collected in
\cite[Theorem~3.3]{KYY}. The same theorem gives the dimension
$\lfloor g^2/4\rfloor$ of each irreducible component of $\Sg_g$
and the density of the open locus on which the $a$-number is one.

For part~(2), let $b:B\to A$ be the minimal isogeny from a
superspecial abelian variety. Its existence and the stated
factorization property are recalled in \cite[Section~4]{GH}.
Since $a(A)=1$, the kernel of the pullback polarization
$b^*\lambda$ is $B[F^{s-1}]$ by
\cite[Theorems~2.2 and~3.1]{OdaOort}, as formulated in
\cite[Theorem~11.5]{Pieper}.

It remains to identify the dual lattice $L^t$, where $L=D(B)$.
Set $r=s-1$ and $K=B[F^r]$. The inclusion $K\hookrightarrow B$
induces a surjection $L\to D(K)$. Since $K$ is the kernel of the
polarization $b^*\lambda:B\to B^\vee$, exactness of contravariant
Dieudonn\'e theory identifies the kernel of this surjection with
the image of $D(B^\vee)$ in $L$, namely $L^t$. On the other hand,
$K$ is also the kernel of the relative Frobenius
$F^r_{B/k}:B\to B^{(p^r)}$. Applying the same argument to this
isogeny identifies the kernel of the same surjection with the image
of $D(B^{(p^r)})$ in $L$, namely $F^rL$. Thus
$L^t=F^rL=F^{s-1}L$.
\end{proof}
\section{A rigid flag ending at a superspecial product}\label{sec:lattices}

Assume in this section that $p$ is odd. Let $D$ be a Dieudonn\'e lattice of rank $2g$ over $W=W(k)$. We assume
that $D$ is superspecial, meaning that $FD=VD$. Since $FV=p$,
it follows that $F^2D=pD$. Equip $D[1/p]$ with the alternating pairing
$\langle\, ,\,\rangle$ coming from the polarization. We assume
that $D$ is self-dual for this pairing. 

\begin{definition}
Suppose that $p$ is odd. Let $D$ be a self-dual superspecial
Dieudonn\'e lattice of rank $2g$ over $W=W(k)$, with alternating
pairing $\langle\, ,\,\rangle$. Inside $D[1/p]$, set
\[
 F^{-1}D=\{z\in D[1/p]:Fz\in D\}.
\]
Since $FD\subseteq D$, this lattice contains $D$. Set
$\tau=p^{-1}F^2$. The operator $\tau$ preserves both lattices and
therefore acts on $F^{-1}D/D$. We define
\[
 V_D=(F^{-1}D/D)^{\tau=1}.
\]
Thus an element of $V_D$ is a class $\bar z$ modulo $D$ satisfying
$\tau(\bar z)=\bar z$. A \emph{skeleton representative} of this
class is a lift $z\in F^{-1}D$ for which $\tau(z)=z$, or
equivalently $F^2z=pz$.
\end{definition}

\begin{proposition}
The space $V_D$ has dimension $g$ over $\F_{p^2}$, and every
element of $V_D$ has a skeleton representative. Choose a unit
$c\in W(\F_{p^2})$ satisfying $\sigma(c)=-c$. For
$\bar z,\bar w\in V_D$, choose skeleton representatives $z,w$.
Then
\begin{equation}\label{e:herm}
 h_D(\bar z,\bar w)=c\,p\langle Fz,w\rangle \pmod p
\end{equation}
defines a nondegenerate Hermitian form on $V_D$ with respect to
the conjugation $a\mapsto a^p$ of $\F_{p^2}$. If $D=D_1\perp D_2$
is an orthogonal direct sum of polarized Dieudonn\'e lattices,
then $V_D=V_{D_1}\perp V_{D_2}$ for the forms defined using the
same choice of $c$.
\end{proposition}

\begin{proof}
We first describe the vectors in $V_D$. Since $D$ is superspecial,
it has a $W$-basis $e_1,f_1,\ldots,e_g,f_g$ with $Fe_i=f_i$ and
$Ff_i=pe_i$. Thus $F^{-1}D$ has basis $e_i,p^{-1}f_i$ for
$1\leq i\leq g$. Modulo $D$, the classes of the $e_i$ vanish,
and the classes of $p^{-1}f_1,\ldots,p^{-1}f_g$ form a
$k$-basis of $F^{-1}D/D$. Equivalently, Frobenius identifies this
quotient semilinearly with $D/FD$ by sending the class of
$p^{-1}f_i$ to the class of $e_i$.

Each vector $p^{-1}f_i$ is fixed by $\tau$. Since $\tau$ acts on
scalars by $\sigma^2$, its action on the coefficients of a class
in $F^{-1}D/D$ is $a\mapsto a^{p^2}$. The class is therefore
fixed precisely when all its coefficients belong to $\F_{p^2}$.
This proves that $\dim_{\F_{p^2}}V_D=g$. Lifting these coefficients
to $W(\F_{p^2})$ gives a representative fixed by $\tau$, as
claimed.

We next check that \eqref{e:herm} is independent of the lifts.
The unit $c$ may be taken to be the Teichm\"uller lift of a nonzero
element of trace zero in $\F_{p^2}$. Since $F^2D=pD$, we have
$F^{-1}D=p^{-1}FD$. Self-duality of $D$ and the identity
$\langle Fx,Fy\rangle=p\,\sigma(\langle x,y\rangle)$ then give
\[
 (FD)^t=p^{-1}FD,\qquad (F^{-1}D)^t=FD.
\]
For $z,w\in F^{-1}D$, both $Fz$ and $pw$ belong to $D$.
Hence $p\langle Fz,w\rangle=\langle Fz,pw\rangle$ is integral.
Changing $w$ by an element of $D$ changes this expression by an
element of $pW$, since $Fz\in D$. Changing $z$ by $d\in D$
adds $p\langle Fd,w\rangle$, which also belongs to $pW$ because
$Fd\in (F^{-1}D)^t$. Thus the residue depends only on
$\bar z$ and $\bar w$.

For skeleton vectors $x,y$, applying the Frobenius identity twice
gives $\sigma^2(\langle x,y\rangle)=\langle x,y\rangle$.
Consequently the integral expression in \eqref{e:herm} belongs to
$W(\F_{p^2})$, and its residue lies in $\F_{p^2}$. The form is
conjugate-linear in the first variable and linear in the second,
since $F$ acts on coefficients by $\sigma$. To check Hermitian
symmetry, use $F^2z=pz$ to obtain
\[
 \sigma\bigl(\langle Fz,w\rangle\bigr)
 =p^{-1}\langle F^2z,Fw\rangle
 =\langle z,Fw\rangle
 =-\langle Fw,z\rangle.
\]
Since $\sigma(c)=-c$, reduction modulo $p$ gives
$h_D(\bar z,\bar w)^p=h_D(\bar w,\bar z)$.

Finally, suppose $\bar z$ is orthogonal to every element of $V_D$.
Since $c$ is a unit, \eqref{e:herm} implies that
$\langle Fz,w\rangle\in W$ for every skeleton vector
$w\in F^{-1}D$. These vectors span $F^{-1}D$ over $W$, as the
basis $e_i,p^{-1}f_i$ above shows. It follows that
$Fz\in(F^{-1}D)^t=FD$, and hence $z\in D$. Thus $\bar z=0$,
proving nondegeneracy. For an orthogonal direct sum
$D=D_1\perp D_2$, Frobenius preserves each summand and the cross
pairings in \eqref{e:herm} vanish. This proves the last assertion.
\end{proof}

For a subspace $U$ of $V_D$, write $U^\perp$ for its orthogonal
complement. The following observation will be applied to a factor
of a product after specialization.

\begin{lemma}\label{l:co}
Let $D\subset L$ be superspecial lattices of rank $2s$ in the same
rational module, with $s\ge2$. Suppose that $D^t=D$ and
$L^t=F^{s-1}L$. Set $Q=L\cap F^{-1}D$ and
$U=(Q/D)^{\tau=1}$. Then $U^\perp\subset U$. In particular, every
element of $U^\perp$ has norm zero.
\end{lemma}

\begin{proof}
Let $z\in F^{-1}D$ be a skeleton representative of a class in
$U^\perp$. By \eqref{e:herm}, $\langle Fz,w\rangle$ is integral for
every skeleton vector $w\in Q$. These vectors span $Q$ over $W$,
since $Q$ is the intersection of two lattices obtained by extending
scalars from their skeletons. Hence $Fz\in Q^t$. The dual of an
intersection of full lattices is the sum of their duals, as one sees
by writing the lattices in an elementary divisor basis. Therefore
\[
 Fz\in Q^t=L^t+(F^{-1}D)^t=F^{s-1}L+FD .
\]
It follows that $z\in F^{s-2}L+D\subset L$. Since $z\in F^{-1}D$,
we have $z\in Q$, proving $U^\perp\subset U$. Every vector of
$U^\perp$ is now orthogonal to itself.
\end{proof}

\begin{lemma}\label{l:flag}
Let $X_1$ and $X_2$ be principally polarized superspecial abelian
varieties of positive dimension, and give $X=X_1\times X_2$ the
product polarization. Set $D=D(X)$ and $V_i=V_{D(X_i)}$, so that
$V_D=V_1\perp V_2$. For the source lattice $H$ of a rigid polarized
flag ending at $X$, write
\[
 T(H)=\big((H\cap F^{-1}D)/D\big)^{\tau=1}.
\]
There is a choice of flag for which $T(H)=(n_1+n_2)^\perp$, where
$n_i\in V_i$ and $h_D(n_i,n_i)\ne 0$ for each $i$. Thus the line
perpendicular to $T(H)$ is spanned by a vector whose projection
onto each factor has nonzero Hermitian norm.
\end{lemma}

\begin{proof}
Set $g=\dim X$. By Proposition~\ref{p:LO}, there is a rigid
polarized flag ending at $X$. Write its chain of Dieudonn\'e
lattices as $D=M_0\subset\cdots\subset M_{g-1}=H$. We first
determine the dimension of $T(H)$. Rigidity gives
$M_{g-2}=D+FH$, so the last quotient in the flag is $H/(D+FH)$.
This quotient has dimension $g-1$ over $k$. Since $H/FH$ has
dimension $g$, the image of $D$ in $H/FH$ has dimension one.
It follows that the natural map $D/FD\to H/FH$ has kernel of
dimension $g-1$.

This kernel is $(D\cap FH)/FD$. Frobenius identifies it with the
space occurring in the definition of $T(H)$ by the semilinear
isomorphism
\[
 (H\cap F^{-1}D)/D \longrightarrow (D\cap FH)/FD
\]given by $\bar z\longmapsto \overline{Fz}$.
Both $D$ and $H$ are superspecial, so $\tau=p^{-1}F^2$ preserves
both lattices and acts bijectively on the space on the left.
Passing to the $\tau$-fixed vectors gives a space of the same
dimension over $\F_{p^2}$. Thus $T(H)$ is a hyperplane in $V_D$.
Moreover, the source polarization gives $H^t=F^{g-1}H$.
Lemma~\ref{l:co}, applied with $L=H$ and $s=g$, now shows that
the line $T(H)^\perp$ is isotropic. Choose a nonzero vector $n$
on this line. Then $T(H)=n^\perp$ and $h_D(n,n)=0$.

We next choose the vector that we would like to have in place of
$n$. Each $V_i$ is a nonzero, nondegenerate Hermitian space, so it
contains a vector of nonzero norm. Multiplying a vector by
$b\in\F_{p^2}^\times$ multiplies its norm by $b^{p+1}$. Since the
norm map from $\F_{p^2}^\times$ to $\F_p^\times$ is surjective,
we may choose $n_1\in V_1$ of norm $1$ and $n_2\in V_2$ of norm
$-1$. The two summands are orthogonal, so $n_1+n_2$ has norm zero,
although each of its components has nonzero norm. The linear map
from the line spanned by $n$ to the line spanned by $n_1+n_2$
which sends $n$ to $n_1+n_2$ is therefore an isometry. By Witt's extension theorem \cite[Theorem~3.4]{SprehnWahl}, the
isometry between these two lines extends to an isometry $u$ of
$V_D$ satisfying $u(n)=n_1+n_2$. In
particular, $uT(H)=(n_1+n_2)^\perp$.

It remains to show that this new hyperplane comes from a flag
ending at the same $X$. We first lift $u$ to the lattice $D$.
By \cite[Corollaries~2.8 and~2.9]{Ghitza}, every similitude of the
residual Hermitian space lifts to an integral Dieudonn\'e
similitude. To apply this result, we compare the residual pairing
in that reference with $h_D$. On our skeleton, Frobenius sends the
class of $z$ in $V_D$ to the class of $x=Fz$ modulo $FD$. If
$y=Fw$ as well, then $Fy=F^2w=pw$, and hence
\[
 c\langle x,Fy\rangle
   =c\,p\langle Fz,w\rangle
   \equiv h_D(\bar z,\bar w)\pmod p.
\]
The skeleton in \cite{Ghitza} uses the convention $F^2x=-px$.
To pass from that convention to ours, choose
$t\in W(\F_{p^4})$ whose residue lies outside $\F_{p^2}$ and
set $a=t-\sigma^2(t)$. Then $a$ is a unit and $\sigma^2(a)=-a$.
Thus multiplication by $a$ carries the skeleton defined by
$F^2x=-px$ onto the one defined by $F^2x=px$. It also identifies
their quotients modulo $F$, since $\sigma(a)/a$ is a unit in
$W(\F_{p^2})$. Under this identification the pairing changes by
the factor $c\,a\sigma(a)$, as one sees from
\[
 c\langle ax,F(ay)\rangle
   =c\,a\sigma(a)\langle x,Fy\rangle.
\]
This factor is fixed by $\sigma$, since $\sigma(c)=-c$ and
$\sigma^2(a)=-a$. Its reduction therefore belongs to
$\F_p^\times$, so the two pairings have the same isometries.
Both identifications commute with the action of integral
Dieudonn\'e similitudes. The lifting result consequently gives
a similitude $\widetilde u$ of $D$ inducing $u$ on $V_D$.

Extend $\widetilde u$ to $D[1/p]$ and set
$H_i=\widetilde u(M_i)$. Since $\widetilde u$ preserves $D$, the
new chain still begins with $H_0=D$. It commutes with $F$ and $V$,
and it scales the polarization pairing by a $p$-adic unit. In
particular, $H_i^t=\widetilde u(M_i^t)$. Thus the successive
quotients, the polarization conditions and the rigidity formula
are all preserved. The hyperplane of the new source lattice is
$T(H_{g-1})=uT(H)$.

We finally realize this chain by isogenies of abelian varieties.
Choose $m$ large enough that $p^mD\subseteq p^mH_i\subseteq D$
for every $i$. By contravariant Dieudonn\'e theory, the quotient
$D/p^mH_i$ of $D/p^mD$ corresponds to a subgroup scheme
$K_i\subseteq X[p^m]$. The inclusion $H_{i-1}\subseteq H_i$
gives $K_i\subseteq K_{i-1}$. Thus, on setting $Y_i=X/K_i$, we
obtain isogenies $Y_i\to Y_{i-1}$. Since $H_0=D$, we have
$K_0=X[p^m]$, and multiplication by $p^m$ identifies $Y_0$
with $X$.

To check that these isogenies give the prescribed lattices, let
$q_i:X\to Y_i$ be the quotient map. Since $K_i\subseteq X[p^m]$,
there is an isogeny $r_i:Y_i\to X$ such that $r_iq_i=[p^m]_X$.
By construction, $q_i^*D(Y_i)=p^mH_i$. It follows from
$q_i^*r_i^*=p^m$ that, under the rational identification given
by $r_i^*$, the lattice of $Y_i$ is precisely
\[
 (r_i^*)^{-1}\bigl(D(Y_i)\bigr)
   =p^{-m}q_i^*D(Y_i)=H_i.
\]
Give $Y_i$ the pullback of the principal polarization of $X$
along $r_i$. The isogenies and these polarizations have
$p$-power degree, so their kernels are determined by their
Dieudonn\'e modules. The lattice conditions verified above
therefore give a rigid polarized flag. Its source is superspecial,
since its Dieudonn\'e lattice $H_{g-1}=\widetilde u(H)$ is
superspecial. This flag ends at $X$ and has
$T(H_{g-1})=(n_1+n_2)^\perp$, as required.
\end{proof}
\section{Specialization of polarized product decompositions}\label{sec:trait}

Let $\mathcal X$ be a principally polarized abelian scheme over a
discrete valuation ring $R$ with fraction field $K$. We first note
how a polarized decomposition behaves under specialization. This
observation will also be used for a nonsupersingular Newton polygon
in Section~\ref{sec:mixed}.

\begin{lemma}\label{l:product-specialization}
Let $R$ be the valuation ring of $K$. Suppose that the geometric
special fibre of $\mathcal X$ is isomorphic, as a polarized abelian
variety, to $X_1\times X_2$ with its product polarization. Assume
that each $X_i$ is indecomposable, meaning that it cannot itself be
written as a polarized product of two positive-dimensional factors.

Suppose that the geometric generic fibre also admits a nontrivial
polarized product decomposition, and fix such a decomposition. Then
it has exactly two factors. After a finite extension $K'/K$ with
valuation ring $R'$, these factors extend to polarized abelian
schemes $\mathcal X_1$ and $\mathcal X_2$ over $R'$, and the chosen
decomposition extends to an isomorphism
\[
  \mathcal X_{R'} \simeq \mathcal X_1\times_{R'}\mathcal X_2
\]
of polarized abelian schemes. After interchanging the two factors
if necessary, the geometric special fibre of $\mathcal X_i$ is
isomorphic to $X_i$ as a polarized abelian variety for $i=1,2$.
\end{lemma}

\begin{proof}
The decomposition of $\mathcal X_{\bar K}$ into indecomposable
polarized factors and the projections onto these factors are defined
over a finite extension of $K$. Replacing $R$ by a valuation ring
above it, we may assume that these maps are defined over $K$.

For each factor, projection followed by inclusion gives an
endomorphism $e$ of $\mathcal X_K$ satisfying $e^2=e$. Since the
polarization is a product, $e$ is self-adjoint for this polarization.
The abelian scheme $\mathcal X$ is the N\'eron model of its generic
fibre. Thus $e$ extends uniquely over $R$
\cite[Section~1.2, Proposition~8]{BLR}. Uniqueness preserves the
relations among the projectors, including self-adjointness. In
particular the map $x\mapsto(ex,(1-e)x)$ identifies $\mathcal X$
with $\ker(1-e)\times\ker(e)$, with inverse given by addition. The
two factors are abelian schemes, orthogonal for the polarization.
The restriction of the polarization to each factor is principal,
since their product is principal. Applying this to all the projectors
extends the generic polarized decomposition over $R$.

Each factor has positive relative dimension, so its special fibre
accounts for at least one indecomposable factor of the special fibre. The special
fibre has precisely two such factors. It follows that the
decomposable generic fibre has exactly two factors and that their
special fibres are indecomposable. Uniqueness of the polarized
decomposition as embedded abelian subvarieties identifies these
special fibres with the prescribed $X_1,X_2$, up to order
\cite[Corollaire~2]{Fpolar}. This also applies when $X_1$ and $X_2$ are isomorphic.
\end{proof}

Set $X=X_1\times X_2$ and suppose that $X_1,X_2$ are superspecial. Above their
product, Lemma~\ref{l:flag} gives a choice of flag whose normal
vector has a component of nonzero norm in each factor. We use that
choice to restrict the generic factors in the preceding lemma.

\begin{proposition}\label{p:exclude}
Suppose that $p$ is odd and that each $X_i$ is indecomposable as a
principally polarized abelian variety, of dimension $s_i\geq 2$.
Let $y\in\calP'_\eta(k)$ be a flag as in Lemma~\ref{l:flag}.
Consider a family in $\calP'_\eta$ over a discrete valuation ring
whose geometric special member is $y$. If the geometric generic
endpoint is decomposable, it has precisely two indecomposable
polarized factors. After reordering, their dimensions are $s_1,s_2$,
and each has $a$-number at least two.
\end{proposition}

\begin{proof}
Write $R$ for the discrete valuation ring, $K$ for its fraction field
and $\mathcal X/R$ for the abelian scheme at the end of the flag.
By Lemma~\ref{l:product-specialization}, after a finite extension of
$K$ the two generic factors extend over $R$ and specialize to
$X_1,X_2$ up to order.

Fix one of the factors over $R$. Denote it by $\mathcal A$, its
projection by $\pi:\mathcal X\to\mathcal A$, and its principal
polarization by $\lambda_{\mathcal A}$. Its special fibre is some
$X_i$ of dimension $s=s_i$. The composite of the arrows of the flag
is an isogeny $\rho:Y_R\to\mathcal X$ from a fixed superspecial
abelian variety $Y$. Thus $\mathcal A_{\bar K}$ is supersingular and
has positive $a$-number. Suppose its $a$-number is one. By
Proposition~\ref{p:LO}, there is a minimal superspecial isogeny
$b:B\to\mathcal A_{\bar K}$, and the pullback of
$\lambda_{\mathcal A}$ has kernel $B[F^{s-1}]$. Since $Y$ is
superspecial, the universal property of $b$ gives a homomorphism
$h:Y_{\bar K}\to B$ such that $bh=\pi\rho$.

We next extend this identity to the special fibre. The superspecial
variety $B$ is a product of supersingular elliptic curves over
$\bar K$. Each of these elliptic curves has a model over $k$, since
its $j$-invariant is algebraic over $\F_p$. We may therefore choose
a model $B_0/k$ and an identification $(B_0)_{\bar K}\simeq B$.
Homomorphisms between abelian varieties over an algebraically
closed field are unchanged by extension to a larger algebraically
closed field. In particular $b^*\lambda_{\mathcal A}$ is the base
change of a polarization $\eta_B$ on $B_0$, and
$\ker\eta_B=B_0[F^{s-1}]$. After a further finite extension of $K$
the maps $b$ and $h$ are defined over $K$. The N\'eron mapping
property now extends them over $R$, using the constant model $B_{0,R}$.
By uniqueness of extension, both $bh=\pi\rho$ and
$b^*\lambda_{\mathcal A}=\eta_B$ hold over $R$. On the special
fibre the kernel of $b$ is therefore contained in the finite group
scheme $\ker\eta_B$. Its source and target have the same dimension,
so the specialized map $b:B_0\to X_i$ is an isogeny.

We now work on the geometric special fibre. Set $D_i=D(X_i)$ and
$H=D(Y)$. Using $\rho^*$, identify the rational Dieudonn\'e modules
of $X$ and $Y$, so that $D_1\oplus D_2\subset H$. The identity
$h^*b^*=\rho^*\pi^*$ identifies the image of $D_i$ with the
displayed $i$-th summand. Since $b^*$ is an isomorphism after
inverting $p$, the image $L=h^*D(B_0)$ is a superspecial lattice
satisfying
\[
 D_i\subset L\subset H\cap D_i[1/p].
\]
Take duals in $D_i[1/p]$ for the pairing given by the principal
polarization of $X_i$. In this identification the pullback by $b$
of that polarization is represented by $L^t\subset L$. Its kernel
is $B_0[F^{s-1}]$, as just proved. The lattice description in
Proposition~\ref{p:LO} therefore gives $L^t=F^{s-1}L$.

Set $U=((L\cap F^{-1}D_i)/D_i)^{\tau=1}\subset V_{D_i}$.
Lemma~\ref{l:co} shows that $U^\perp\subset U$, so every vector in
$U^\perp$ has norm zero. On the other hand, $L\subset H$, so
$U\subset T\cap V_{D_i}$, where $T=(n_1+n_2)^\perp$ is the
hyperplane of our flag. Since $V_{D_1}$ and $V_{D_2}$ are orthogonal,
$T\cap V_{D_i}=n_i^\perp$. It follows that $n_i\in U^\perp$.
But the choice of the flag gives $h_D(n_i,n_i)\ne0$. This
contradiction excludes $a$-number one for either generic factor.
\end{proof}

\section{Supersingular curves of genera five and six}\label{sec:sup}

We now apply the specialization result to products of Jacobians.
The lower bound for the dimension of their deformations comes from
the Torelli locus. Proposition~\ref{p:exclude} gives the upper
bound for the deformations whose endpoints are still products.

\begin{proof}[Proof of Theorem~\ref{thm:sup}]
We first suppose that there are smooth superspecial curves $C_1,C_2$
over $k$ of genera $(s,t)=(2,3)$ or $(3,3)$, and that $p$ is odd.
Set $g=s+t$. The point
$x=\Jac(C_1)\times\Jac(C_2)$, with the product polarization, belongs
to $\Tg_g$. Indeed, it is the polarized Jacobian of the stable curve
obtained by identifying a point on $C_1$ with a point on $C_2$.
Each factor of $x$ is indecomposable. By Lemma~\ref{l:flag} we may
choose a rigid polarized flag $y$ above $x$ to which
Proposition~\ref{p:exclude} applies. Fix its polarized source,
and write $e_\eta\colon\calP'_\eta\to\A_g$ for the endpoint map.

Let $Z$ be an irreducible component of $e_\eta^{-1}(\Tg_g)$
through $y$, with its reduced structure. Since every endpoint is
supersingular, the general point of $Z$ gives the desired curve
as soon as its polarized endpoint is indecomposable. We begin by
bounding $\dim Z$ from below. Consider the map $\calP'_\eta\times\Tg_g\to\A_g\times\A_g$
given by $e_\eta$ and the inclusion of $\Tg_g$. The inverse image of the diagonal is the fibre product $\calP'_\eta\times_{\A_g}\Tg_g$.
Since $\A_g$ is smooth, its diagonal is locally cut out by
$\dim\A_g$ equations. One may make this calculation on schemes
by choosing a full symplectic level $N\ge3$ prime to $p$ and a
lift of $y$ and $x$ to that level. This finite \'etale change on
the moduli stacks preserves local dimensions. The intersection
dimension theorem and Proposition~\ref{p:LO} now give
\[
 \dim Z\ \geq\ \left\lfloor\frac{g^2}{4}\right\rfloor
             +(3g-3)-\frac{g(g+1)}{2}.
\]
For $g=5$ the right side is $6+12-15=3$, and for $g=6$ it is
$9+15-21=3$.

Suppose that the geometric generic endpoint of $Z$ is decomposable.
We apply Proposition~\ref{p:exclude} to a family whose generic point
is the generic point of $Z$ and whose special point maps to $y$.
For this, take the normalized blow-up of $Z$ at $y$. The inverse
image of $y$ on the blow-up is a nonempty effective Cartier
divisor. The local ring at the generic point of a component of
its inverse image on the normalization is a discrete valuation
ring with fraction field $k(Z)$ and centre $y$. Pulling back the
universal flag gives the required family. Its geometric special
fibre is the chosen flag after extension of the residue field.
Proposition~\ref{p:exclude} shows that the two generic factors
have dimensions $s,t$ and that each has $a$-number at least two.

For $j=2,3$, denote by $B_j$ the closed subset of $\Sg_j$ where
the $a$-number is at least two. The general member of each
component of $\Sg_j$ has $a$-number one, by
\cite[Theorem~3.3]{KYY}. Thus $\dim B_2\le0$ and $\dim B_3\le1$,
since $\dim\Sg_2=1$ and $\dim\Sg_3=2$. The geometric generic
endpoint considered above lies in the image of $B_s\times B_t$
under the product map. Its closure therefore has dimension at
most $\dim B_s+\dim B_t$. The map $e_\eta$ has finite geometric
fibres, so the same upper bound holds for $\dim Z$. It is at most
one when $g=5$ and at most two when $g=6$. Both contradict
$\dim Z\ge3$.

The geometric generic endpoint is therefore indecomposable.
Consequently a dense open part of $Z$ maps to smooth
supersingular Jacobians. Its image has dimension at least three,
by quasi-finiteness of $e_\eta$. Since the Torelli map on smooth
curves has finite geometric fibres, the supersingular locus in
$\Mg_g$ has a component of dimension at least three.

It remains to check the characteristics in which we can choose
$C_1$ and $C_2$, and to treat the others. A smooth superspecial
curve of genus two exists for every $p\ge5$
\cite[Proposition~3.2 and Theorem~3.3]{IKO}, and a smooth
superspecial curve of genus three exists for every odd prime
\cite[Theorem~1]{Ibu}. This proves the assertion in genus five
for $p\ge5$ and in genus six for every odd $p$. We may take
$C_1=C_2$ in genus six. In genus five and characteristic three,
Booher and Pries give a smooth supersingular curve
\cite[Theorem~1.2]{BP}. In characteristic two, van der Geer and
van der Vlugt construct smooth supersingular curves of every
positive genus \cite[Theorem~2.1]{vdGvdV}. At each of these smooth
Jacobians, apply the intersection dimension theorem directly to
$\Tg_g\cap\Sg_g$ in $\A_g$. The lower bound is again three.
Smooth Jacobians form an open subset of $\Tg_g$, so this also
proves the dimension assertion in the remaining characteristics.
\end{proof}

\section{Newton polygon amalgamation in genus at most five}\label{sec:mixed}

We turn to Theorem~\ref{thm:five}. For $d=3,4$, let $\nu_d$ be
the polygon whose slopes are $1/d$ and $(d-1)/d$, each with
multiplicity $d$. We first consider the genus-five polygon
$\xi=\nu_3\oplus\ssg^2$. Its slopes are $1/3,1/2,2/3$,
with multiplicities $3,4,3$, respectively. Pries explains why a
dimension estimate over the entire boundary leaves this case open
\cite[Example~4.6(3)]{Pries}. We shall make the estimate at a
product of Jacobians of genera two and three.

\begin{lemma}\label{l:mixed}
In every prime characteristic, there exists a smooth curve of genus
five with Newton polygon $\nu_3\oplus\ssg^2$.
\end{lemma}

\begin{proof}
Choose a smooth genus-two curve $C_2$ of $p$-rank zero and a smooth
genus-three curve $C_3$ with polygon $\nu_3$. The first exists by
\cite[Theorem~4.1]{AP}, and the second by \cite[Lemma~5.1]{AP}.
The polygon of $C_2$ is $\ssg^2$. Indeed, a slope $a/b$ strictly
between $0$ and $1/2$, in lowest terms, occurs at least $b$ times
and so does its complement $1-a/b$. This requires at least six
slopes, whereas $C_2$ has only four. Glue the two curves at one
point and let $x$ be the point of $\A_5$ represented by the
polarized product $\Jac(C_2)\times\Jac(C_3)$. Then
$x\in\Tg_5\cap\A_5[\xi]$, where $\A_5[\xi]$ denotes the stratum
with polygon exactly $\xi$.

Write $\xi(j)$ for the height of the polygon at the integer $j$.
The codimension of the Newton stratum is
$\sum_{j=1}^5\lceil\xi(j)\rceil$
\cite[Section~2.4]{Pries}. Here the five heights are
$1/3,2/3,1,3/2,2$, and their ceilings sum to seven. Thus the
Newton stratum has dimension $15-7=8$. Since $\Tg_5$ has
dimension $12$ and $\A_5$ is smooth of dimension $15$, every
component $Z$ of the intersection through $x$ has dimension at
least $12+8-15=5$.

Suppose that the geometric generic point of $Z$ is decomposable.
As in the proof of Theorem~\ref{thm:sup}, pass to full level
prime to $p$ and take a discrete valuation ring with fraction field
$k(Z)$ and centre $x$. The product at $x$ has two indecomposable
factors of dimensions two and three. Lemma~\ref{l:product-specialization}
therefore shows that the generic product also has two indecomposable
factors of these dimensions. In particular a product of dimensions
one and four cannot specialize to $x$.

Each of the two generic factors is the Jacobian of a smooth curve.
Indeed, the geometric generic point of $Z$ is in $\Tg_5$, so it is
the Jacobian of a stable curve of compact type. Its indecomposable
polarized factors are the Jacobians of the components of positive
genus. Both have $p$-rank zero since their product has $p$-rank
zero. The loci of smooth curves of $p$-rank zero in genera two
and three have dimensions $2\cdot2-3=1$ and $2\cdot3-3=3$,
respectively \cite[Theorem~4.1]{AP}. Taking their polarized
products gives a locus of dimension at most four. The points of
attachment contribute no parameters to the Jacobian. Our assumption
would therefore give $\dim Z\le4$, contrary to the lower bound of
five. The general point of $Z$ is consequently indecomposable and
hence is the Jacobian of a smooth curve with polygon $\xi$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:five}]
Let $g=g_1+g_2$, let $\zeta$ be the prescribed sum, and write $f$
for its $p$-rank. If $g-f\le2$, the polygon is determined by $f$.
In fact, after removing the $f$ zero slopes and the $f$ unit slopes,
at most four slopes remain. The denominator argument above shows
that all are $1/2$. Every $p$-rank occurs on a smooth genus-$g$
curve \cite[Theorem~4.1]{AP}. This settles genus two and every
positive $p$-rank in genus three. In genus three a sum of $p$-rank
zero comes from an elliptic curve and a genus-two curve of $p$-rank
zero, so the required polygon is $\ssg^3$. A smooth supersingular
curve of genus three exists in every characteristic
\cite[proof of Theorem~4.3(1)]{Pries}.

In genus four every symmetric Newton polygon occurs on a smooth
curve, and in genus five the same holds for every polygon of
positive $p$-rank \cite[Corollaries~4.4 and~4.5]{Pries}. It
remains to consider genus five and $f=0$. If $\zeta$ has a slope
$a/b$ strictly between $0$ and $1/2$, the summand containing it
also contains its complement. These slopes together account for
at least $b$ dimensions in that summand. Each summand has
dimension at most four, so $b$ is either three or four and $a=1$.
The pair occurs with exactly $b$ copies of each slope, and all
remaining slopes are $1/2$. We are thus left with the three
possibilities $\nu_4\oplus\ssg$, $\nu_3\oplus\ssg^2$ and $\ssg^5$.
The first occurs by \cite[Corollary~4.1(2)]{Pries}, the second
by Lemma~\ref{l:mixed}, and the third by Theorem~\ref{thm:sup}.
\end{proof}

\bibliographystyle{abbrv}
\bibliography{references}
\end{document}